\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\usepackage{array}
\usepackage{fancyvrb}
\usepackage{newunicodechar}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{∧}{\ensuremath{\wedge}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Fn}{\mathcal{F}}
\newcommand{\Aff}{\mathcal{A}}
\newcommand{\Tg}{\mathcal{T}}
\newcommand{\MC}{\operatorname{MC}}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\commit}{847247eee74fa403e6f7564fe31f62b00b84e68b}
\newcommand{\repo}{\url{https://github.com/xennygrimmato/math/tree/847247eee74fa403e6f7564fe31f62b00b84e68b/tools/mc222}}
\newcommand{\leanrepo}{\url{https://github.com/xennygrimmato/math/tree/847247eee74fa403e6f7564fe31f62b00b84e68b/research/mm/lean-mc222}}

\title{The multiplicative complexity of $2\times 2$ matrix\\ multiplication over $\F_2$ is seven}
\author{Vaibhav Tulsyan}
\date{26 November 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $c_{ij}=a_{i1}b_{1j}\oplus a_{i2}b_{2j}$ $(i,j\in\{1,2\})$ be the four entries of the product of two $2\times2$ matrices over $\F_2$, viewed as Boolean functions of the eight entries. We show that every circuit over the basis $\{\wedge,\oplus,1\}$ that computes all four of them has at least seven AND gates. The circuit model is unrestricted: an AND gate may multiply any two affine combinations of the inputs and of earlier AND outputs, and intermediate functions may have any degree, with $x^2=x$. Strassen's algorithm gives seven AND gates, so the multiplicative complexity is exactly $7$. The classical lower bounds of Winograd and of Hopcroft and Kerr concern algorithms over polynomials and do not transfer to this model. The lower bound has two supports. First, short lemmas, proved here, reduce the question to a finite search, which two separately written programs carry out: an exact search over spaces of truth tables, and a SAT encoding split into 1080 cubes, each refuted by CaDiCaL 2.1.3 with an LRAT proof that \code{lrat-check} accepts. The two programs share no code but rely on the same lemmas. Second, the statement is proved in Lean~4 with Mathlib. The Lean proof proves the reductions and the meaning of its own cube encoding, and it discharges $360$ cubes with \code{bv\_decide}. Its trusted base is the Lean kernel together with the Lean compiler and runtime, which carry out $365$ Boolean evaluations. By the same external pipeline we also show that the product of a $1\times2$ and a $2\times3$ matrix over $\F_2$ has multiplicative complexity $6$; this second result is not formalized.
\end{abstract}

\section{Introduction}

The multiplicative complexity of a Boolean function, or of a list of Boolean functions, is the least number of AND gates in a circuit over the basis $\{\wedge,\oplus,1\}$ that computes it \cite{BoyarPeraltaPochuev00,BoyarFind18}. XOR gates and the constant $1$ are free. So every input of an AND gate is an affine combination, over $\F_2$, of the circuit inputs and of the outputs of earlier AND gates, and every circuit output is such a combination.

Write the inputs as $x=(a_{11},a_{12},a_{21},a_{22},b_{11},b_{12},b_{21},b_{22})\in\F_2^8$ and let $c_{ij}(x)=a_{i1}b_{1j}+a_{i2}b_{2j}$, with addition in $\F_2$.

\begin{theorem}\label{thm:main}
The multiplicative complexity of the map $\F_2^8\to\F_2^4$, $x\mapsto(c_{11},c_{12},c_{21},c_{22})$, is $7$.
\end{theorem}

The upper bound is Strassen's algorithm \cite{Strassen69}, which has no divisions and integer coefficients and therefore works over $\F_2$ (Proposition~\ref{prop:strassen}). The content of Theorem~\ref{thm:main} is the lower bound: no circuit with six AND gates exists.

\begin{theorem}\label{thm:123}
Let $a=(a_1,a_2)\in\F_2^{1\times2}$ and $B=(b_{kj})\in\F_2^{2\times3}$. The multiplicative complexity of the map $\F_2^8\to\F_2^3$, $(a,B)\mapsto aB$, is $6$.
\end{theorem}

\paragraph{Why the classical bound does not apply.} Winograd \cite{Winograd71} proved that seven multiplications are necessary to multiply two $2\times2$ matrices whose entries are indeterminates over an infinite field, even when the algorithm may use commutativity, that is, for quadratic algorithms; the algorithm must produce the product as an identity of polynomials. Hopcroft and Kerr \cite{HopcroftKerr71} proved the bound for algorithms that do not use commutativity, and their argument gives bilinear rank at least $7$ over $\F_2$ (see \cite[\S1.1]{Wang26}). A Boolean circuit is weaker in what it must achieve and stronger in what it may use. It needs to be correct only on the $256$ points of $\F_2^8$, so it computes functions, not polynomials, and the relation $x^2=x$ holds. An AND gate may take as input an earlier AND output, so intermediate functions can have degree above two, and terms of high degree may later collapse to degree two. The proof behind the standard passage from general arithmetic circuits to quadratic ones, Strassen's homogenization \cite{Strassen73}, does not carry over to this model (Section~\ref{sec:arith}). For one or two quadratic output functions over $\F_2$, Mirwald and Schnorr proved that circuits whose gates have only affine inputs are optimal \cite{MirwaldSchnorr92}, as stated in \cite[\S2.1]{BoyarFind18}; Boyar and Find state that the corresponding question for more outputs is open \cite[\S5]{BoyarFind18}. The matrix product has four outputs.

\paragraph{What is claimed.} Theorem~\ref{thm:main} has two supports.
\begin{enumerate}
\item[(a)] \emph{External pipeline.} Lemmas~\ref{lem:normal}--\ref{lem:sym} and~\ref{lem:helpers}, proved by hand in Section~\ref{sec:lemmas}, reduce the lower bound to a finite computation, which was carried out by two programs that share no code: an exact search (Method A, Section~\ref{sec:exact}) and a SAT encoding whose $1080$ cubes are refuted with LRAT proofs checked by \code{lrat-check} from the drat-trim repository (Method B, Section~\ref{sec:sat}).
\item[(b)] \emph{Lean proof.} The theorem \code{MC222.mc\_eq\_seven : MC = 7} is proved in Lean~4 with Mathlib (Section~\ref{sec:lean}). The reductions and the meaning of the cube encoding are proved in Lean; $360$ cubes are discharged by \code{bv\_decide}. The proof depends on $365$ auxiliary axioms, each stating that one compiled Boolean evaluation returned \code{true}, so it trusts the Lean compiler and runtime in addition to the kernel.
\end{enumerate}
Section~\ref{sec:trust} lists what each support trusts and states in what sense (a) and (b) are independent. Theorem~\ref{thm:123} is proved by the external pipeline only, with the same level of support as (a) and no Lean proof (Section~\ref{sec:other}).

\paragraph{Prior statements.} The bounds $6\le \MC\le 7$ were stated publicly on 4 September 2026 in an unrefereed, machine-generated register, which describes the choice between $6$ and $7$ as open \cite{SDMF149,SDMF180,SDML088}; the lower bound $6$ there comes from a two-dimensional subspace of the outputs (Remark~\ref{rem:six}). For polynomial multiplication over $\F_2$, Morse gives a proof (unrefereed preprint, with a Lean~4 formalization) that the unrestricted multiplicative complexity of multiplying two polynomials with four coefficients is $9$, and that the values for two and three coefficients are $3$ and $6$ \cite{Morse26}; matrices are not treated there. In a search on 26 November 2026 we found no statement of the equality $\MC=7$ for the $2\times2$ matrix product. That search used general web search and arXiv and was not exhaustive; some sources were seen only as search snippets. So the lower bound $6$ was known, and the exact value $7$ appears to be new. If an earlier statement exists, we would be glad to cite it. We did not search the literature for Theorem~\ref{thm:123} separately.

\section{The model}\label{sec:model}

Let $\Fn$ be the $\F_2$-algebra of functions $\F_2^8\to\F_2$ with pointwise operations. It is a vector space of dimension $256$, and every $f\in\Fn$ satisfies $f^2=f$. Write $x_1,\dots,x_8$ for the coordinate functions, in the order $a_{11},a_{12},a_{21},a_{22},b_{11},b_{12},b_{21},b_{22}$. Let
\[
\Aff=\spn\{1,x_1,\dots,x_8\},\qquad \Tg=\spn\{c_{11},c_{12},c_{21},c_{22}\}.
\]

\begin{definition}\label{def:circuit}
A \emph{circuit with $k$ gates} is a sequence $g_1,\dots,g_k\in\Fn$ such that $g_i=L_iR_i$ for some $L_i,R_i\in S_{i-1}$, where $S_j=\Aff+\spn\{g_1,\dots,g_j\}$. It \emph{computes} a set of functions $Y$ if $Y\subseteq S_k$. The \emph{multiplicative complexity} $\MC(Y)$ is the least $k$ for which a circuit with $k$ gates computes $Y$.
\end{definition}

A circuit over $\{\wedge,\oplus,1\}$ with $k$ AND gates gives such a sequence: list the AND gates in topological order. Each XOR node computes an element of the current space $S_j$, and NOT is XOR with $1$. Conversely each $L_i$, $R_i$ and each output in $S_k$ is a finite XOR of generators. So Definition~\ref{def:circuit} is the usual multiplicative complexity. Nothing restricts the degree of $g_i$ as a polynomial.

We call a gate $g_i$ a \emph{reducer} if $g_i\in(S_{i-1}+\Tg)\setminus S_{i-1}$ and a \emph{helper} if $g_i\notin S_{i-1}+\Tg$ (every gate of a shortest circuit is one or the other, by Lemma~\ref{lem:normal}(d)).

\begin{proposition}[Strassen over $\F_2$]\label{prop:strassen}
$\MC(\Tg)\le 7$. Explicitly, with
\begin{align*}
m_1&=(a_{11}+a_{22})(b_{11}+b_{22}), & m_2&=(a_{21}+a_{22})\,b_{11}, & m_3&=a_{11}(b_{12}+b_{22}),\\
m_4&=a_{22}(b_{11}+b_{21}), & m_5&=(a_{11}+a_{12})\,b_{22}, & m_6&=(a_{11}+a_{21})(b_{11}+b_{12}),\\
m_7&=(a_{12}+a_{22})(b_{21}+b_{22}),
\end{align*}
one has $c_{11}=m_1+m_4+m_5+m_7$, $c_{12}=m_3+m_5$, $c_{21}=m_2+m_4$ and $c_{22}=m_1+m_2+m_3+m_6$.
\end{proposition}

\begin{proof}
These are Strassen's identities \cite{Strassen69} with all signs replaced by $+$, which is valid in characteristic $2$. Expanding, for example, $m_3+m_5=a_{11}b_{12}+a_{11}b_{22}+a_{11}b_{22}+a_{12}b_{22}=c_{12}$; the other three are similar. The circuit file \code{results/circuit\_mm222\_7\_p2.txt} contains exactly these seven products, in the order $m_1,m_2,m_4,m_5,m_7,m_3,m_6$, and these four outputs; \code{verify\_circuit.py} evaluates it on all $256$ inputs and accepts it.
\end{proof}

\section{Arithmetic lower bounds and the Boolean model}\label{sec:arith}

Bilinear algorithms are circuits in the sense of Definition~\ref{def:circuit} in which every $L_i$ is a linear form in the $a$'s and every $R_i$ a linear form in the $b$'s. Quadratic algorithms allow every $L_i,R_i\in\Aff$. Hence
\[
\MC(\Tg)\;\le\;\text{(quadratic complexity)}\;\le\;\text{(bilinear rank over }\F_2)=7 ,
\]
and Theorem~\ref{thm:main} shows that all three equal $7$.
Lower bounds for general arithmetic circuits over an infinite field are reduced to the quadratic case by homogenization \cite{Strassen73}. One expands each intermediate polynomial $f$ into homogeneous parts $f=f^{(0)}+f^{(1)}+f^{(2)}+\cdots$ and uses that for a product
\[
(fg)^{(2)}=f^{(0)}g^{(2)}+f^{(1)}g^{(1)}+f^{(2)}g^{(0)} ,
\]
so that the degree-two parts of all intermediates are computed by one new product $f^{(1)}g^{(1)}$ per gate. In $\Fn$ there is no grading that is multiplicative in this way. Functions are represented by multilinear polynomials, and the product of two multilinear monomials $x_Sx_{S'}$ is $x_{S\cup S'}$, whose degree $|S\cup S'|$ can be smaller than $|S|+|S'|$. For instance $g=x_1x_2$ has no constant or linear part, yet $g\cdot g=x_1x_2$ and $g\cdot x_1=x_1x_2$. So the quadratic part of a product depends on quadratic and higher parts of the factors, and the induction behind homogenization does not go through. We know of no quadratic map over $\F_2$ whose unrestricted multiplicative complexity is known to be smaller than its quadratic complexity; for one or two outputs there is none \cite{MirwaldSchnorr92}. So no known general argument transfers the bound $7$ to the Boolean model.

\begin{remark}[the bound $6$]\label{rem:six}
Let $J=\begin{pmatrix}0&1\\1&1\end{pmatrix}$, so that $\spn\{I,J\}\subset M_2(\F_2)$ is a copy of $\F_4$, and let $W=\{\sum_{i,j}\Lambda_{ij}c_{ij}:\Lambda\in\spn\{I,J\}\}\subseteq\Tg$, the plane used in \cite{SDMF180}. Each nonzero $\Lambda$ is invertible, so by the computation in the proof of Lemma~\ref{lem:first} each nonzero element of $W$ has alternating rank $8$. A product of two affine functions has alternating rank at most $2$. In a quadratic circuit with $s$ products, write a basis $f_1,f_2$ of $W$ as affine functions plus the sums of the products indexed by $S_1,S_2\subseteq\{1,\dots,s\}$; then $f_1+f_2$ uses $S_1\triangle S_2$, so $|S_1|,|S_2|,|S_1\triangle S_2|\ge4$, and $12\le|S_1|+|S_2|+|S_1\triangle S_2|=2|S_1\cup S_2|\le2s$. Hence the quadratic complexity of $W$ is at least $6$. By the theorem of Mirwald and Schnorr for two outputs, as stated in \cite[\S2.1]{BoyarFind18}, it equals $\MC(W)$, and $\MC(\Tg)\ge\MC(W)\ge6$. We have not read the proof in \cite{MirwaldSchnorr92}, and nothing below uses this remark. The lemmas of Section~\ref{sec:lemmas} alone give only $\MC(\Tg)\ge5$: four reducers, and a first gate that is a helper (Lemmas~\ref{lem:count} and~\ref{lem:first}). The computation is needed to exclude exactly $6$.
\end{remark}

\section{Reductions}\label{sec:lemmas}

This section proves the lemmas used by the computations. Lemmas~\ref{lem:normal}--\ref{lem:sym} and~\ref{lem:helpers} are used; Lemma~\ref{lem:first} only explains why $720$ cubes of Method B are trivial. Table~\ref{tab:use} records which support uses which lemma.

For a circuit, write each $L_i$, $R_i$ as an $\F_2$-combination of the \emph{generators} $1,x_1,\dots,x_8$, $g_1,\dots,g_{i-1}$. When the generators are linearly independent, the coefficient vector of an element of $S_{i-1}$ is unique.

\begin{lemma}[normal form]\label{lem:normal}
\begin{enumerate}
\item[(a)] If in a circuit one replaces $g_i$ by $g_i'=g_i+s$ with $s\in S_{i-1}$, and $g_i'=L_i'R_i'$ with $L_i',R_i'\in S_{i-1}$, then the result is a circuit with the same spaces $S_j$ for all $j$.
\item[(b)] For $u,v\in S_{i-1}$: $(u+1)v-uv\in S_{i-1}$, and $u'v'-uv\in S_{i-1}$ for every basis $(u',v')$ of $\spn\{u,v\}$.
\item[(c)] Every circuit with the least number $m$ of gates computing $\Tg$ can be transformed, gate by gate in increasing order and without changing any space $S_j$, into one in which, for each $i$, $L_i$ and $R_i$ have constant coefficient $0$ and their coefficient vectors are the reduced row-echelon basis of a two-dimensional space (pivot of $L_i$ before pivot of $R_i$, each vector zero at the other's pivot). The plane spanned by the linear parts of $L_1$ and $R_1$ does not change. For every $k\ge m$, appending $k-m$ gates $x_1x_2$ then gives a circuit with exactly $k$ gates in this form that computes $\Tg$.
\item[(d)] In a circuit with the least number of gates computing $\Tg$, every gate satisfies $g_i\notin S_{i-1}$, so $\dim S_i=9+i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $S_{i-1}$ is unchanged and $S_{i-1}+\spn\{g_i'\}=S_{i-1}+\spn\{g_i\}$. By induction on $j\ge i$ the spaces $S_j$ agree, so every later factor $L_j,R_j$ still lies in $S_{j-1}$ and every later gate is still a product of two elements of the previous space.
(b) $(u+1)v=uv+v$. The bases of a two-dimensional space over $\F_2$ are the ordered pairs of distinct nonzero elements of $\{u,v,u+v\}$, and $u(u+v)=uv+u$ and $(u+v)v=uv+v$ because $u^2=u$ and $v^2=v$; the products for the other bases follow by symmetry.
(d) If $g_i\in S_{i-1}$, delete it. The spaces $S_j$ for $j>i$ do not change, and later factors, expressed through the remaining generators, still lie in the previous spaces. This gives a shorter circuit.
(c) By (d) the generators are linearly independent. Treat $i=1,\dots,m$ in order. If either coefficient vector of $L_i$, $R_i$ (constant dropped) is zero, or the two are equal, then $g_i$ is a product of a constant and an element of $S_{i-1}$, or of $u+\epsilon$ and $u+\epsilon'$ with $\epsilon,\epsilon'\in\{0,1\}$; in both cases $g_i\in S_{i-1}$, contradicting (d). So the two vectors span a two-dimensional space. By (b) the product of its reduced echelon basis, without constants, differs from $g_i$ by an element of $S_{i-1}$, and by (a) replacing $g_i$ by this product changes no space $S_j$. The circuit is still shortest, so (d) applies to the later gates. Adding constants and changing the basis do not change the span of the linear parts, which gives the statement about gate $1$. Finally the appended gates $x_1x_2$ have coefficient vectors $e_1,e_2$, which are in reduced echelon form, and they do not shrink $S_k$.
\end{proof}

Define $\rem(S)=\dim(S+\Tg)-\dim S$ for subspaces $S\supseteq\Aff$ of $\Fn$.

\begin{lemma}[counting]\label{lem:count}
$\rem(\Aff)=4$. Let $S\supseteq\Aff$ and $g\notin S$. If $g\in S+\Tg$ then $\rem(S+\spn\{g\})=\rem(S)-1$ and $S+\spn\{g\}=S+\spn\{t\}$ for some $t\in\Tg\setminus S$. Otherwise $\rem(S+\spn\{g\})=\rem(S)$. Consequently, in a circuit with the least number $m$ of gates computing $\Tg$, exactly $4$ gates are reducers and $m-4$ are helpers, and a state $S_j$ with $\rem(S_j)>k-j$ cannot be extended to a $k$-gate circuit computing $\Tg$.
\end{lemma}

\begin{proof}
The multilinear monomials form a basis of $\Fn$. The four functions $c_{ij}$ are sums of the eight distinct monomials $a_{ik}b_{kj}$, each used once, so they are linearly independent modulo $\Aff=\spn\{1,x_1,\dots,x_8\}$, and $\rem(\Aff)=4$. If $g=s+t$ with $s\in S$, $t\in\Tg$, then $S+\spn\{g\}=S+\spn\{t\}$, $S+\spn\{g\}+\Tg=S+\Tg$, and the dimension of $S$ grows by one. If $g\notin S+\Tg$, both $\dim S$ and $\dim(S+\Tg)$ grow by one. A circuit computes $\Tg$ exactly when $\rem(S_k)=0$. By Lemma~\ref{lem:normal}(d) every gate of a shortest circuit is a reducer or a helper, and each reducer lowers $\rem$ by exactly one.
\end{proof}

For $P,Q,R\in\GL_2(\F_2)$ let $\varphi_{P,Q,R}(A,B)=(PAQ^{-1},QBR^{-1})$, let $G_0$ be the set of these maps and let $\tau(A,B)=(B^{\mathsf T},A^{\mathsf T})$. The map $(P,Q,R)\mapsto\varphi_{P,Q,R}$ is an injective homomorphism into $\GL_8(\F_2)$, since $PAQ^{-1}=A$ for all $A$ forces $P=Q=I$, and then $BR^{-1}=B$ forces $R=I$. One has $\tau^2=1$ and $\tau\varphi_{P,Q,R}\tau=\varphi_{R^{-\mathsf T},Q^{-\mathsf T},P^{-\mathsf T}}$, so $G:=G_0\cup G_0\tau$ is a group. The maps in $G_0$ preserve the span of the $a$-coordinates and $\tau$ does not, so $\tau\notin G_0$ and $|G|=2\cdot6^3=432$. A plane is a two-dimensional subspace of $\F_2^8$; there are $255\cdot254/6=10795$ of them. Identify $\alpha\in\F_2^8$ with the linear form $\ell_\alpha(x)=\sum_k \alpha_kx_k$; then $\ell_\alpha\circ\sigma=\ell_{\sigma^{\mathsf T}\alpha}$. So composition with $\sigma$ maps a product of two linear forms with plane $P$ of coefficient vectors to one with plane $\sigma^{\mathsf T}P$. The rule $P\mapsto\sigma^{\mathsf T}P$ is a right action of $G$ on planes, and the orbit of $P$ is $\{\sigma^{\mathsf T}P:\sigma\in G\}$; this is the set that \code{orbits.py} computes.

\begin{lemma}[symmetry]\label{lem:sym}
For $\sigma\in G$, the map $f\mapsto f\circ\sigma$ is an algebra automorphism of $\Fn$ with $\Aff\circ\sigma=\Aff$ and $\Tg\circ\sigma=\Tg$. If $g_1,\dots,g_m$ is a circuit computing $\Tg$, so is $g_1\circ\sigma,\dots,g_m\circ\sigma$, with spaces $S_j\circ\sigma$. In a shortest circuit $g_1=L_1R_1$ with $L_1,R_1\in\Aff$ whose linear parts $\ell_\alpha,\ell_\beta$ are independent; replacing the circuit by its image under a suitable $\sigma$ and applying Lemma~\ref{lem:normal}(c), one may assume that $\spn\{\alpha,\beta\}$ is any prescribed plane in the $G$-orbit of the original one, and that $(L_1,R_1)$ is its reduced echelon basis.
\end{lemma}

\begin{proof}
Composition with a bijection preserves sums and products. Since $\sigma$ is linear and invertible, $\Aff\circ\sigma=\Aff$. Under $\varphi_{P,Q,R}$ the product $AB$ becomes $P(AB)R^{-1}$, whose entries are linear combinations of the entries $c_{ij}$; under $\tau$, it becomes $B^{\mathsf T}A^{\mathsf T}=(AB)^{\mathsf T}$, whose entries are a permutation of the $c_{ij}$. So $\Tg\circ\sigma\subseteq\Tg$, with equality by invertibility. Then $(g_i\circ\sigma)=(L_i\circ\sigma)(R_i\circ\sigma)$ with factors in $S_{i-1}\circ\sigma$, and $\Tg=\Tg\circ\sigma\subseteq S_m\circ\sigma$. The first factors become $\ell_{\sigma^{\mathsf T}\alpha}$ and $\ell_{\sigma^{\mathsf T}\beta}$ plus constants. The independence of $\alpha,\beta$ is Lemma~\ref{lem:normal}(c)--(d); constants and the choice of basis are removed by Lemma~\ref{lem:normal}(c), which changes no space and keeps the plane of gate $1$.
\end{proof}

\begin{proposition}[computed]\label{prop:orbits}
The $10795$ planes fall into $72$ orbits under $G$, of sizes $4,6^2,9,12^2,18^3,27^2,36^5,54^5,72^2,108^{19},216^{23},432^7$ (exponents are multiplicities). This was computed twice: by \code{orbits.py}, which builds all $432$ elements of $G$, checks that each is linear, invertible and preserves $\Aff+\Tg$, and writes \code{plane\_orbits.txt}; and by \code{src/main.rs}, which closes each plane under six generators of $G_0$ and the transposition after checking the same properties on truth tables. Both choose the lexicographically least pair $(\alpha,\beta)$ with $\alpha<\beta<\alpha\oplus\beta$ (as $8$-bit masks, bit $k-1$ for $x_k$) as representative, and both give the same $72$ representatives and the same sizes.
\end{proposition}

\begin{lemma}[the first gate is a helper]\label{lem:first}
For $f\in\Fn$ put $\Phi_f(y,z)=f(y+z)+f(y)+f(z)+f(0)$. If $f$ has degree at most $2$, $\Phi_f$ is a symmetric bilinear form with zero diagonal; we call its rank the \emph{alternating rank} of $f$. If $\alpha,\beta\in\F_2^8$ are linearly independent, then $\ell_\alpha\ell_\beta\notin\Aff+\Tg$.
\end{lemma}

\begin{proof}
The map $f\mapsto \Phi_f$ is linear, vanishes on $\Aff$, and sends $\ell_\alpha\ell_\beta$ to the form with matrix $\alpha\beta^{\mathsf T}+\beta\alpha^{\mathsf T}$, of rank $2$. For $t=\sum\mu_{ij}c_{ij}\ne0$ we have $t=\sum_{i,j,k}\mu_{ij}a_{ik}b_{kj}$, so $\Phi_t$ has the matrix $\begin{pmatrix}0&M\\M^{\mathsf T}&0\end{pmatrix}$ in the $(A,B)$ coordinates, where $M_{(i,k),(k',j)}=\mu_{ij}\delta_{kk'}$. After reordering, $M$ is block diagonal with two blocks equal to $\mu$, so $\operatorname{rank}\Phi_t=2\operatorname{rank}M=4\operatorname{rank}\mu\in\{4,8\}$. Hence $\Phi_{\ell_\alpha\ell_\beta}\neq \Phi_t$ for every $t\in\Tg$.
\end{proof}

\begin{lemma}[helper sets]\label{lem:helpers}
Suppose $\MC(\Tg)\le 6$. Then for one of the $72$ orbit representatives $(\alpha,\beta)$ there is a circuit $g_1,\dots,g_6$ computing $\Tg$, in the normal form of Lemma~\ref{lem:normal}(c), with $(L_1,R_1)$ the reduced echelon basis of $\spn\{\ell_\alpha,\ell_\beta\}$, and a set $H\subseteq\{1,\dots,6\}$ with $|H|=2$, such that every $i\notin H$ satisfies
\[
g_i\in W_i:=\Aff+\Tg+\spn\{g_j: j\in H,\ j<i\}.
\]
Moreover the set $H$ constructed in the proof contains $1$.
\end{lemma}

The repository's README calls this lemma ``lemma H''. Its last sentence is not needed for the proof of Theorem~\ref{thm:main} from Method B, which runs all $15$ sets $H$; it explains why the $720$ cubes with $1\notin H$ are trivial. The Lean proof uses it (Section~\ref{sec:lean}).

\begin{proof}
Take a shortest circuit, with $m\le 6$ gates; $m\ge4$ by Lemma~\ref{lem:count}. By Lemma~\ref{lem:sym} we may assume that its first plane is a representative and, by Lemma~\ref{lem:normal}(c), that it is in normal form. These operations keep the number of gates, so the circuit is still shortest. The substitution maps each $S_j$ to $S_j\circ\sigma$ and, since $\Tg\circ\sigma=\Tg$, maps reducers to reducers and helpers to helpers; the normal-form step changes no $S_j$. By Lemma~\ref{lem:count} there are $m-4$ helpers. Append $6-m$ padding gates $x_1x_2$ and let $H$ consist of the helpers and the padding positions; then $|H|=(m-4)+(6-m)=2$, and the circuit still computes $\Tg$. We show $S_{i-1}\subseteq W_i$ for $i\le m$ by induction on $i$. For $i=1$, $S_0=\Aff$. For $j<i$: if $j\in H$ then $g_j\in W_i$ by definition; if $j\notin H$ then $g_j$ is a reducer, so $g_j\in S_{j-1}+\Tg\subseteq W_j+\Tg=W_j\subseteq W_i$. Hence for each reducer $g_i\in S_{i-1}+\Tg\subseteq W_i$. Padding positions lie in $H$. Finally $g_1$ is a helper by Lemma~\ref{lem:first}, so $1\in H$.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{>{\raggedright}p{0.16\textwidth}>{\raggedright}p{0.25\textwidth}>{\raggedright}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}}
\toprule
statement & exact search (A) & SAT with proofs (B) & Lean (Section~\ref{sec:lean})\\
\midrule
Lemma~\ref{lem:normal} & no constants; one product per plane; $\dim S_j=9+j$ & no constants; echelon pair; padding & proved for gates $2$--$6$ by a replacement lemma; padding\\
Lemma~\ref{lem:count} & pruning $\rem>b$; reducer successors $S+\spn\{t\}$ & only through Lemma~\ref{lem:helpers} & replaced by a dimension count\\
Lemma~\ref{lem:sym}, Prop.~\ref{prop:orbits} & $72$ roots (Rust orbits) & $72$ roots (Python orbits) & proved; the $72$ Python representatives re-checked\\
Lemma~\ref{lem:first} & not used & not used (explains timings) & proved by \code{bv\_decide}; halves the cubes needed\\
Lemma~\ref{lem:helpers} & not used & the $15$ cube constraints per root & proved for $H=\{1,h\}$; $5$ cubes per root\\
\bottomrule
\end{tabular}
\caption{Use of the reductions. Methods A and B depend on Lemmas~\ref{lem:normal}, \ref{lem:count} and~\ref{lem:sym} and on the orbit computation, which each method performs with its own code. The Lean proof depends on none of the hand proofs.}
\label{tab:use}
\end{table}

\section{Method A: exact search over spaces}\label{sec:exact}

The program \code{src/main.rs} (889 lines of Rust at the pinned commit, including the problem of Section~\ref{sec:other}; no dependencies) decides whether a $k$-gate circuit computes $\Tg$ by depth-first search over the spaces $S_j$, stored as $256$-bit truth tables. By Lemma~\ref{lem:normal}(d) it suffices to consider gates with $g_j\notin S_{j-1}$, so $\dim S_j=9+j$ and the remaining budget is $b=k-j$, a function of $S_j$. A state is identified by the fully reduced echelon basis of $S_j$ modulo $\Aff$, which determines $S_j$. Failed states are stored with this full key in a hash set, so two different states are never identified. The cache depends only on the state and is therefore sound; it is cleared at the start of each root, so per-root counts are deterministic.

At a state $S$ the program computes $\rem(S)$ and stops if $\rem(S)>b$ (Lemma~\ref{lem:count}). Its successors are the spaces $S+\spn\{uv\}$ with $u,v\in S$ and $uv\notin S$; by Lemma~\ref{lem:normal}(b) constants may be dropped from $u$ and $v$. These are produced in two classes.

\emph{Reducers.} For fixed $u$, the map $v\mapsto uv$ is linear. Gaussian elimination of the products of $u$ with a basis of $S$, reduced modulo $S+\Tg$ and tagged with their coordinates in $(S+\Tg)/S$, yields the subspace of classes $t\in(S+\Tg)/S$ that some $uv$ hits. The union over all $2^{\dim S-1}-1$ nonzero $u$, enumerated in Gray-code order, is the set of reachable classes; each nonzero class $t$ gives the successor $S+\spn\{t\}$ (Lemma~\ref{lem:count}).

\emph{Helpers}, only when $\rem(S)<b$. The program enumerates one pair $u<v<u\oplus v$ per plane of $S/\spn\{1\}$, which suffices by Lemma~\ref{lem:normal}(b), keeps the products with $uv\notin S+\Tg$, and removes duplicates by the reduced residue of $uv$ modulo $S$. Since $(S+\spn\{w\})\setminus S=w+S$, this residue determines the successor, and the deduplication is exact.

The roots are the $72$ states $\Aff+\spn\{\ell_\alpha\ell_\beta\}$ (Lemma~\ref{lem:sym}, Proposition~\ref{prop:orbits}).

\paragraph{Result for $k=6$.} Command: \code{target/release/mc222 mm222 6 -{}-threads 4}. All $72$ roots report no circuit. The log \code{results/exact\_k6\_orbits.log} records $3{,}547{,}604$ visited states in $462.1$\,s wall time on four threads. Sixty-nine roots visit between $42{,}196$ and $42{,}358$ states; roots $4$, $5$ and $36$ visit $211{,}365$, $211{,}267$ and $211{,}169$. An earlier log from a build that kept its cache of failed states across the roots of one thread (commit 61cf603) recorded the same verdicts with $3{,}546{,}906$ states in $396.8$\,s, and $10{,}943$ states for $k=5$ without orbit reduction; such a cache is sound.

\section{Method B: SAT with checked refutations}\label{sec:sat}

The program \code{gen\_cnf.py} (249 lines of Python at the pinned commit, written separately from the Rust code) writes a CNF formula over truth tables at all $256$ input points. Encodings of this kind, with one copy of the circuit per input point, have been used to compute the multiplicative complexity of S-boxes \cite{Stoffelen16}. Gate positions are numbered from $1$ here and from $0$ in the code and in Lean.

\emph{Gates.} Gate $i$ has coefficient variables $\lambda_i,\rho_i\in\F_2^{7+i}$ over $x_1,\dots,x_8,g_1,\dots,g_{i-1}$, with constraints stating that both are nonzero, that the first nonzero position of $\lambda_i$ precedes that of $\rho_i$, and that each is zero at the other's first nonzero position. This is the normal form of Lemma~\ref{lem:normal}(c). At each point $p$ the value of the linear part is built by the recursion $X(p)=X(p-2^h)\oplus s_h$, $h$ the highest set bit of $p$, the contributions of earlier gates are added, and $g_i(p)=L_i(p)\wedge R_i(p)$, all by Tseitin clauses with constant folding.

\emph{Outputs.} Each $c_{ij}$ gets free coefficients for $1$, $x_1,\dots,x_8$ and $g_1,\dots,g_6$, and the combination must equal $c_{ij}(p)$ at all $256$ points.

\emph{Cubes.} For a representative $(\alpha,\beta)$, gate $1$ is fixed to the reduced echelon basis of $\spn\{\alpha,\beta\}$. For a set $H$ of two positions, each gate $i\notin H$ gets fresh variables $e,\ell_1,\dots,\ell_8,\mu_1,\dots,\mu_4$ and $\gamma_j$ $(j\in H,\ j<i)$ with the constraint $g_i=e+\sum\ell_kx_k+\sum\mu_tc_t+\sum\gamma_jg_j$ at all $256$ points, that is, $g_i\in W_i$ (Lemma~\ref{lem:helpers}). The faithfulness claim for the encoding is: the formula for $(\alpha,\beta,H)$ is satisfiable if and only if a circuit as in Lemma~\ref{lem:helpers} exists for this $(\alpha,\beta)$ and $H$. Only the direction from circuit to satisfying assignment is needed; it is supported by reading and testing, not by a formal proof (Section~\ref{sec:trust}).

There are $72\cdot\binom{6}{2}=1080$ cubes. The cubes with $1\notin H$ are unsatisfiable by Lemma~\ref{lem:first}; they were run anyway as a consistency check, and each is refuted in about $0.1$\,s. A typical formula, root $0$ with $H=\{1,4\}$, has $42{,}036$ variables and $152{,}710$ clauses ($2.89$\,MB).

\paragraph{Result for $k=6$.} Command at the pinned commit: \code{python3 run\_sat.py <cadical> <lrat-check> 3 6}, then \code{python3 summarize\_sat.py out/sat\_k6/results.tsv}. For each cube, \code{run\_sat.py} generates the formula, runs CaDiCaL 2.1.3 \cite{CaDiCaL2} (\code{-q -{}-lrat=true -{}-binary=false}), checks the LRAT proof \cite{CruzFilipe17} with \code{lrat-check} from drat-trim \cite{Wetzler14} (commit \code{2e3b2dc0ecf938add}\allowbreak\code{bd779d42877b6ed69d9a985}), accepts the check only if the checker prints the line \code{c VERIFIED}, records sizes and SHA-256 hashes of formula and proof, and deletes both. All $1080$ cubes are unsatisfiable and all $1080$ proofs are reported \code{c VERIFIED}. The formulas total $3.05$\,GB ($2.68$--$2.96$\,MB each) and the proofs $5.41$\,GB ($0.40$--$54.05$\,MB each; the largest is root $65$, $H=\{1,2\}$). In the committed record solving took $0.33$\,h CPU in total (at most $17.2$\,s per cube) and checking $0.08$\,h; a second run took $0.59$\,h and $0.13$\,h on a more loaded machine. Most of the work is in $H=\{1,2\}$, $\{1,3\}$ and $\{1,4\}$ ($685$\,s, $263$\,s and $116$\,s in the committed record); the $720$ cubes with $1\notin H$ took $56$\,s together.

\paragraph{Proof objects.} An LRAT check certifies that the formula file it was given has no satisfying assignment, provided the checker is correct; it does not certify that the formula expresses the intended statement. The proofs are not stored in the repository. The file \code{results/sat\_k6\_results.tsv} lists, for each cube, the representative, $H$, verdict, check result, times, and the size and SHA-256 hash of the formula and of the proof. It contains $1080$ distinct formula hashes and $864$ distinct proof hashes: $216$ pairs of cubes with $1\notin H$ have byte-identical proofs, for example root $0$ with $H=\{2,5\}$ and $H=\{3,4\}$, because the refutation uses only the clauses of gate $1$ and the variable numbering of those clauses coincides. CaDiCaL is deterministic for a fixed build, so one script regenerates all of them: \code{run\_all.sh} at the pinned commit builds the pinned solver and checker and reruns everything. In a second run of the same pipeline, on the same machine with the same binaries, every one of the $1080$ formula hashes and $1080$ proof hashes was identical to the committed record. This shows that the pipeline is deterministic; it is not an independent confirmation. With a solver built by another compiler the proof hashes may differ, and the proofs then have to be checked rather than compared. Regenerating the formula for root $0$ with $H=\{1,4\}$ reproduces its recorded hash \code{8561c7e2\ldots}. Any subset of cubes can be regenerated and re-checked in minutes.

\begin{proof}[Proof of Theorem~\ref{thm:main} from the external pipeline]
The upper bound is Proposition~\ref{prop:strassen}. Suppose $\MC(\Tg)\le6$. By Lemma~\ref{lem:helpers} some cube of Method B has a circuit satisfying all its constraints, and the formula of that cube is then satisfiable. All $1080$ formulas are unsatisfiable. Separately, by Lemmas~\ref{lem:normal}, \ref{lem:count} and~\ref{lem:sym} some shortest circuit, with $m\le6$ gates, has its first space $S_1$ equal to one of the $72$ roots of Method A. Its spaces $S_1\subset\dots\subset S_m$ form a path of successors in the sense of Section~\ref{sec:exact}, along which the pruning bound of Lemma~\ref{lem:count} never applies, and the search stops with success at any state with $\rem=0$, so no padding is needed. Method A finds no such path.
\end{proof}

\section{Validation and reproduction}\label{sec:validation}

Both programs were run on small problems with known answers. Each circuit found by either program, and each model of a satisfiable formula decoded into a circuit, was checked by \code{verify\_circuit.py}, which re-defines the targets and evaluates the circuit at every input. Table~\ref{tab:val} gives the results recorded in the repository's README for the validation part of \code{run\_all.sh}; the SAT runs here do not write proofs.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{>{\raggedright}p{0.25\textwidth}>{\raggedright}p{0.06\textwidth}>{\raggedright}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}}
\toprule
problem & value & (A) exact search & (B) SAT\\
\midrule
$\F_4$ product, $4$ inputs & $3$ & $k=2$ none, $k=3$ found & $k=2$ UNSAT, $k=3$ SAT\\
$2$-term polynomials, $4$ inputs & $3$ \cite{Morse26} & $k=2$ none, $k=3$ found & $k=2$ UNSAT, $k=3$ SAT\\
$3$-term polynomials, $6$ inputs & $6$ \cite{Morse26} & $k=5$ none, $k=6$ found & $k=5$ UNSAT ($60$\,s), $k=6$ SAT ($9$\,s)\\
$\langle2,2,1\rangle$, $6$ inputs & $4$ & $k=3$ none, $k=4$ found & $k=3$ UNSAT, $k=4$ SAT\\
$\langle2,2,2\rangle$, $k=5$ & & none ($72$ roots, $75$ states; all $10795$ planes, $10975$ states) & root $0$ UNSAT ($5$\,s)\\
$\langle2,2,2\rangle$, $k=7$ & & found with $m_1,m_2$ fixed ($0.7$\,s) & $H=\{1,2,3\}$, no root: SAT ($77$\,s)\\
\bottomrule
\end{tabular}
\caption{Validation runs, as recorded in \code{tools/mc222/README.md}. Times are wall-clock on one core for (B).}
\label{tab:val}
\end{table}

For $\F_4$ multiplication the lower bound $3$ follows from Lemma~\ref{lem:count} and the argument of Lemma~\ref{lem:first}: with two gates and $\rem=2$ both gates would be reducers, and the first, a product of two linear forms, would lie in $\Aff+\Tg$, while the three nonzero target combinations have alternating rank $4$. The SAT run for $k=7$ uses $H=\{1,2,3\}$, the analogue of Lemma~\ref{lem:helpers} with three helpers, and fixes no gate; the decoded circuit is correct on all inputs, which shows that the encoding admits genuine circuits.

\paragraph{Reproduction.} At the pinned commit, \code{./run\_all.sh [ext\_dir]} clones and builds CaDiCaL at tag \code{rel-2.1.3} and drat-trim at the commit above, builds the Rust program, runs the validation cases, recomputes the orbits, runs Method A for $k=6$ and Method B for all $1080$ cubes, and summarizes. Development versions of CaDiCaL should not be used: version 3.1.0 printed a partial model that the decoder misread.

\section{A formal proof in Lean}\label{sec:lean}

The folder \code{research/mm/lean-mc222} of the repository contains a Lean~4 proof of Theorem~\ref{thm:main}, for Lean 4.36.0 and Mathlib v4.36.0. It was written after the external pipeline. It neither runs nor trusts the programs of Sections~\ref{sec:exact} and~\ref{sec:sat} or the hand proofs of Section~\ref{sec:lemmas}; it takes the $72$ orbit representatives from \code{plane\_orbits.txt} and checks them.

\paragraph{Statement.} The file \code{MC222/Statement.lean} contains the following definitions (comments removed); \code{MC222/Main.lean} contains the theorem.
\begin{Verbatim}[fontsize=\footnotesize,frame=single,framesep=2mm]
abbrev Pt := Fin 8 → ZMod 2
abbrev Fn := Pt → ZMod 2
def x (k : Fin 8) : Fn := fun p => p k
def a (i k : Fin 2) : Fn := x ⟨2 * i.val + k.val, by omega⟩
def b (k j : Fin 2) : Fn := x ⟨4 + 2 * k.val + j.val, by omega⟩
def c (i j : Fin 2) : Fn := a i 0 * b 0 j + a i 1 * b 1 j
def S {k : ℕ} (g : Fin k → Fn) (j : ℕ) : Submodule (ZMod 2) Fn :=
  Submodule.span (ZMod 2)
    (insert 1 (Set.range x ∪ {f | ∃ i : Fin k, i.val < j ∧ g i = f}))
def IsCircuit {k : ℕ} (g : Fin k → Fn) : Prop :=
  ∀ i : Fin k, ∃ u ∈ S g i, ∃ v ∈ S g i, g i = u * v
def Computes {k : ℕ} (g : Fin k → Fn) : Prop := ∀ i j : Fin 2, c i j ∈ S g k
def HasCircuit (k : ℕ) : Prop := ∃ g : Fin k → Fn, IsCircuit g ∧ Computes g
noncomputable def MC : ℕ := sInf {k | HasCircuit k}
theorem mc_eq_seven : MC = 7
\end{Verbatim}
Here \code{Fn} is the algebra of functions $\F_2^8\to\F_2$, so $f^2=f$ holds. Gates are indexed from $0$: gate $i$ is a product of two elements of $\code{S g i}=\spn\{1,x_0,\dots,x_7,g_0,\dots,g_{i-1}\}$, and the circuit computes the targets if the four $c_{ij}$ lie in \code{S g k}. This is Definition~\ref{def:circuit}. The set in \code{MC} is nonempty because \code{hasCircuit\_seven} proves \code{HasCircuit 7}, so \code{sInf} is its least element.

\paragraph{Proof architecture.} A map $\code{tt}:\Fn\to\code{BitVec 256}$ sends a function to its truth table; it is injective and sends $+$ and $\cdot$ to bitwise XOR and AND, so membership in a span becomes the existence of a $16$-bit coefficient vector. A replacement lemma states that a gate may be replaced by a product $y$ of two elements of the previous space whenever the old gate lies in that space plus $\spn\{y\}$; the circuit stays a circuit and no space shrinks. Composition with a linear map of $\F_2^8$ moves the plane of gate $1$ onto one of the $72$ representatives of \code{plane\_orbits.txt}, and the replacement lemma then puts gates $2$ to $6$ into the normal form of Lemma~\ref{lem:normal}(c). Two \code{native\_decide} checks over $432$ listed maps establish this: each map keeps the targets computed (\code{checkT\_all}), and every echelon pair of $8$-bit masks is sent by some listed map onto a basis of a representative plane (\code{covers\_all}); the group structure of the maps is not used. Lemmas~\ref{lem:count} and~\ref{lem:helpers} are replaced by a dimension count that applies to every $6$-gate circuit: with $U_i=S_{i-1}+\Tg$ one has $\dim U_1=13$ and $\dim U_7\le15$, each helper raises $\dim U$ by one, and gate $1$ is a helper by Lemma~\ref{lem:first}, so all helpers lie in $\{1,h\}$ for some $h\in\{2,\dots,6\}$. The theorem \code{lower\_of\_cubes} proves that a $6$-gate circuit computing $\Tg$ gives a satisfying assignment of one of the $360$ cube propositions \code{Cube} $\alpha$ $\beta$ \code{0} \code{h}, statements about \code{BitVec} variables, and each cube proposition is proved by \code{bv\_decide}, which bit-blasts it, obtains an LRAT certificate from the SAT solver CaDiCaL, and checks the certificate with Lean's LRAT checker, whose soundness is proved in Lean.

\paragraph{Axioms.} The command \code{\#print axioms} gives, in abbreviated form:
\begin{Verbatim}[fontsize=\footnotesize,frame=single,framesep=2mm]
MC222.hasCircuit_seven : [propext, Classical.choice, Quot.sound]
MC222.mc_eq_seven : [propext, Classical.choice, Quot.sound,
  MC222.AT_indep._native.bv_decide.ax_1_24, MC222.ech_exists._native.bv_decide.ax_1_5,
  MC222.first_helper._native.bv_decide.ax_1_25, MC222.checkT_all._native.native_decide.ax_1_1,
  MC222.covers_all._native.native_decide.ax_1_1,
  MC222.cube_r_h._native.bv_decide.ax_1_37   -- one for each of the 72 x 5 cubes]
\end{Verbatim}
In Lean 4.36 each call of \code{bv\_decide} or \code{native\_decide} adds one auxiliary axiom, which states that one compiled Boolean evaluation returned \code{true}. For \code{bv\_decide} the evaluation is the LRAT checker run on the certificate, for example \code{verifyBVExpr cube\_0\_1.\_expr\_def\_1\_32 cube\_0\_1.\_cert\_def\_1\_32 = true}; for \code{native\_decide} it is the decision procedure itself. There are $365$ such axioms: $360$ for the cubes, $3$ for the lemmas \code{AT\_indep} (the functions $1,x_k,c_{ij}$ are independent), \code{ech\_exists} (existence of echelon bases) and \code{first\_helper} (Lemma~\ref{lem:first}), and $2$ for \code{checkT\_all} and \code{covers\_all}. So the trusted base of the Lean proof is the Lean kernel together with the Lean compiler and runtime, which carry out these $365$ evaluations; it is not the kernel alone. The upper bound \code{hasCircuit\_seven} uses only the three standard axioms. The list contains no \code{sorryAx}. A proof checked by the kernel alone would require the kernel to evaluate the cube certificates itself; we have not attempted this.

\paragraph{Sizes and times.} The library has $1396$ hand-written lines in $13$ files and $4057$ generated lines: $72$ files with five cube theorems each, \code{AllCubes.lean}, and \code{OrbitData.lean}, which holds the $432$ maps and $72$ representatives as untrusted certificate data that \code{Orbit.lean} checks. The following times are from one build on a shared machine with load average about $20$. The $72$ cube files, built four at a time, took $4245$\,s wall time; their per-file wall times add up to $16{,}897$\,s, and the slowest file took $427$\,s. Run alone, the cube for root $0$ with $H=\{1,4\}$ took $11$\,s, of which $4.6$\,s in the SAT solver, and the cube for root $9$ with $H=\{1,2\}$, the slowest cube of Method B, took $22$\,s, of which $12.2$\,s in the SAT solver. Each Lean process used $0.9$--$1.0$\,GB of resident memory. The compiled cube files hold the certificates and take $5.7$\,GB. With the cube files built, a full \code{lake build} takes about $6$ minutes, mostly for \code{covers\_all} (about $3$ minutes) and for loading the cube files.

\paragraph{Reproduction.} At the pinned commit, in \code{research/mm/lean-mc222}, the commands \code{lake exe cache get} (which downloads the compiled Mathlib) and \code{lake build} build the library; \code{./check\_axioms.sh} then prints the axioms of \code{MC222.mc\_eq\_seven} and checks the list above. Appendix~\ref{app:repro} gives all commands. The repository folder is
\begin{center}\footnotesize \leanrepo\end{center}

\section{What is trusted}\label{sec:trust}

\emph{Support (a), both methods.} The model (Definition~\ref{def:circuit}) and Lemmas~\ref{lem:normal}--\ref{lem:sym}, proved above; for Method B also Lemma~\ref{lem:helpers}. The orbit computation, done twice by separately written code with identical results (Proposition~\ref{prop:orbits}). The target definitions, which are written separately in each of \code{main.rs}, \code{gen\_cnf.py}, \code{orbits.py} and \code{verify\_circuit.py}.

\emph{Method A.} The correctness of \code{src/main.rs}: exhaustive generation of successors, the exact state key and the pruning. The Rust compiler (rustc 1.97.0 on the machine of the runs). That \code{results/exact\_k6\_orbits.log} was produced by the code at the pinned commit. Consistency checks: according to the repository's README, running a non-representative member of an orbit as root gave the same state count for six orbits; and the search over all $10795$ first gates agrees in verdict with the orbit-reduced search at $k=5$.

\emph{Method B.} The faithfulness of \code{gen\_cnf.py} (Section~\ref{sec:sat}). Evidence beyond reading is the validation table: the known satisfiable and unsatisfiable cases come out right, and decoded models are correct circuits. The proofs were deleted after checking, so the verdict ``all $1080$ proofs verified'' is evidenced only by \code{results/sat\_k6\_results.tsv}. Therefore the trusted base also contains: \code{run\_sat.py}, which calls \code{gen\_cnf.py} with each $(\alpha,\beta,H)$, records the verdict, runs \code{lrat-check} on the same files it hashes, and accepts only the exact line \code{c VERIFIED}; \code{summarize\_sat.py}, which checks that all $72\cdot15$ cubes are present, unsatisfiable and verified; \code{plane\_orbits.txt} as produced by \code{orbits.py}; the Python interpreter; and \code{lrat-check} at the pinned commit, a C program that is not itself verified, including its DIMACS parser, which must accept the comment line that \code{gen\_cnf.py} writes first. CaDiCaL is not trusted.

\emph{Support (b), Lean.} The statement in \code{Statement.lean}, which must express Definition~\ref{def:circuit}, and the Mathlib definitions it uses (\code{Submodule.span}, \code{sInf}). The Lean kernel. The Lean compiler and runtime, for the $365$ evaluations behind the auxiliary axioms. Not trusted: CaDiCaL, \code{gen\_cnf.py}, \code{lrat-check}, the hand proofs of Section~\ref{sec:lemmas}, \code{OrbitData.lean} and the representatives, which \code{checkT\_all} and \code{covers\_all} check.

\emph{Not trusted anywhere.} An earlier search, \code{mc\_span.c}, which first reported that all $72$ orbits fail at $k=6$. It identified states by a $128$-bit hash and ignored collisions, and it produced no proof object. Methods A and B were written without reading it.

\emph{Independence of (a) and (b).} The two supports use different encodings: \code{gen\_cnf.py} writes a CNF over coefficient variables with Tseitin clauses, while the Lean cube propositions are statements about \code{BitVec 256} and \code{BitVec 16} variables that \code{bv\_decide} bit-blasts. They use different checkers: \code{lrat-check}, a C program, against Lean's LRAT checker, whose soundness is proved in Lean. The reductions are proved by hand in (a) and in Lean in (b), and the meaning of the cube encoding is proved only in (b). The SAT solver CaDiCaL appears in both, but in (b) only as an untrusted oracle whose certificates are checked. The supports are not independent in other respects. They have the same authorship and follow the same strategy: first-gate orbits followed by helper cubes. Both use the $72$ representatives computed by \code{orbits.py}, which (b) re-checks with \code{covers\_all}.

\section{Other formats}\label{sec:other}

\paragraph{The format $\langle1,2,3\rangle$.} We prove Theorem~\ref{thm:123}. The inputs are $a_1,a_2,b_{11},b_{12},b_{13},b_{21},b_{22},b_{23}$, in this order, and the targets are $c_j=a_1b_{1j}+a_2b_{2j}$ for $j=1,2,3$; let $\Tg'=\spn\{c_1,c_2,c_3\}$. The six products $a_kb_{kj}$ give $\MC(\Tg')\le6$. The bilinear rank is also $6$: flattening the tensor $\sum_{k,j}a_k\otimes b_{kj}\otimes c_j$ with the six $b$-variables on one side gives a map whose image contains the six independent elements $a_k\otimes c_j$.

For the lower bound, Lemmas~\ref{lem:normal}--\ref{lem:sym} and~\ref{lem:helpers} hold, with the same proofs, after three changes. First, $\rem(\Aff)=3$, since the three targets are sums of disjoint sets of monomials; so a shortest circuit with $m$ gates has $3$ reducers and $m-3$ helpers, and at $k=5$ the helper set has $|H|=2$. Second, the group $G'$ is generated by $(a,B)\mapsto(aQ^{-1},QB)$ for $Q\in\GL_2(\F_2)$ and $(a,B)\mapsto(a,BR)$ for $R\in\GL_3(\F_2)$; then $aB\mapsto aBR$, so $\Tg'\circ\sigma=\Tg'$, and $|G'|=6\cdot168=1008$. There is no transposition, because $\langle3,2,1\rangle$ is a different format. Third, the $10795$ planes fall into $51$ orbits, of sizes $1,7^2,14^2,21^5,42^5,63^3,126^{12},168^2,252^{10},336,504^5,1008^3$, computed by \code{orbits\_mm123.py} and by \code{src/main.rs} with the same representatives and sizes. The analogue of Lemma~\ref{lem:first} holds, since every nonzero element of $\Tg'$ has alternating rank $4$; it is not used.

\emph{Method A.} For $k=5$ and all $51$ roots the search reports no circuit, after $2{,}829{,}011$ states and $199.1$\,s wall time on four threads (log in \code{results/exact\_mm123\_k5\_orbits.log}).

\emph{Method B.} There are $51\cdot\binom52=510$ cubes, produced by \code{gen\_cnf.py mm123} and run by \code{run\_sat\_mm123.py}, which also checks that all cubes are present. All $510$ are unsatisfiable, and all $510$ LRAT proofs are reported \code{c VERIFIED} by \code{lrat-check}. Solving took $145.5$\,s CPU in total and checking $54.4$\,s; the proofs total $1.14$\,GB, the largest $16.5$\,MB (\code{results/sat\_mm123\_k5\_results.tsv}). For the same reason as in Section~\ref{sec:sat} the file has $459$ distinct proof hashes.

\emph{Validation.} At $k=4$ both methods find no circuit, and all $51\cdot4=204$ cubes are refuted with checked proofs (\code{results/sat\_mm123\_k4\_results.tsv}). At $k=6$, Method A finds a circuit with the first two products $a_1b_{11}$, $a_1b_{12}$ fixed ($1.6$\,s; \code{results/circuit\_mm123\_6\_p2.txt}), and the SAT formula with $H=\{1,2,3\}$ and no fixed gate is satisfiable ($5$\,s); both circuits are accepted by \code{verify\_circuit.py}. The script \code{run\_mm123.sh} reruns all of this.

\emph{Status.} Theorem~\ref{thm:123} has the support of (a) for Theorem~\ref{thm:main}: the hand lemmas with the changes above, the exact search, and the SAT refutations with LRAT proofs checked by \code{lrat-check}. The trusted base is that of Section~\ref{sec:trust} with \code{orbits\_mm123.py} and \code{run\_sat\_mm123.py} in place of \code{orbits.py}, \code{run\_sat.py} and \code{summarize\_sat.py}, and the \code{mm123} parts of \code{main.rs}, \code{gen\_cnf.py} and \code{verify\_circuit.py}. It is not proved in Lean.

\begin{remark}[$\langle2,2,1\rangle$]\label{rem:221}
The matrix-vector product $\F_2^{2\times2}\times\F_2^2\to\F_2^2$ has bilinear rank $4$ \cite{HopcroftKerr71}, and both programs give multiplicative complexity $4$ (Table~\ref{tab:val}), without proof objects. It has two outputs, so by Mirwald and Schnorr \cite{MirwaldSchnorr92}, as stated in \cite[\S2.1]{BoyarFind18}, this value equals its quadratic complexity.
\end{remark}

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item What is the least number of multiplications for the $2\times2$ product over $\F_3$ or $\F_4$ in the corresponding model, where gates multiply affine combinations of earlier values and $x^q=x$?
\item What is the multiplicative complexity of $\langle2,2,3\rangle$ over $\F_2$? Hopcroft and Kerr give an algorithm with $11$ multiplications and prove that $11$ are needed without commutativity \cite{HopcroftKerr71}.
\item Does the multiplicative complexity equal the bilinear rank over $\F_2$ for all small matrix formats?
\item Is there a proof of Theorem~\ref{thm:main} that the Lean kernel checks without compiled evaluation?
\item Is there a human-readable proof of Theorem~\ref{thm:main}, for example along the lines of Morse's structural argument for polynomial multiplication \cite{Morse26}?
\end{enumerate}

\section{How this paper was produced}\label{sec:provenance}

The searches, the proofs of the lemmas, the Lean proof and the text of this paper were produced by AI systems. A first search found no six-gate circuit. A second AI-run pass then re-implemented the search as two programs, Methods A and B, without reading the first program. The pipeline was run a second time on the same machine with identical verdicts and hashes. The Lean proof was written after the external pipeline. The AI session that coordinated the work read the Lean statement, printed its axioms, and then deleted every build product of the library and rebuilt it from source on the same machine (75 minutes, 18426 jobs, the same axiom list, no \code{sorryAx}); this shows that the build is reproducible there, not an independent confirmation. No person has checked the proofs or the code. The code, the per-cube records, a seven-gate circuit and the Lean library are in the repository at commit \code{\commit}:
\begin{center}\footnotesize \repo\end{center}

\appendix
\section{Reproduction checklist}\label{app:repro}

The following commands check every computational claim of this paper on a Linux machine with \code{git}, \code{make}, a C compiler, Rust (\code{cargo}) and Python~3 (standard library only). The file \code{research/mm/paper-mc222/REPRODUCE.md} at the pinned commit gives the expected output of each step, the times measured here and what each step does and does not show. The repository is \code{https://github.com/xennygrimmato/math} (formerly \code{xennygrimmato/eth-hamiltonicity}); the commit is \code{\commit}.
\begin{Verbatim}[fontsize=\footnotesize,frame=single,framesep=2mm]
git clone https://github.com/xennygrimmato/math.git repro && cd repro
git checkout <commit above>
cd tools/mc222
./run_all.sh "$PWD/ext"          # builds CaDiCaL rel-2.1.3 and lrat-check; validation;
                                 # Method A (k=6); Method B (1080 cubes, LRAT checked)
python3 compare_results.py results/sat_k6_results.tsv out/sat_k6/results.tsv
python3 verify_circuit.py results/circuit_mm222_7_p2.txt      # Strassen, 7 ANDs
./run_mm123.sh "$PWD/ext"        # Theorem 1.2, both methods
python3 compare_results.py results/sat_mm123_k5_results.tsv \
                           out/sat_mm123_k5/results.tsv
cd ../../research/mm/lean-mc222  # Lean 4.36.0 + Mathlib v4.36.0, via elan
lake exe cache get && lake build && ./check_axioms.sh
\end{Verbatim}
The decisive outputs are \code{ALL CUBES UNSAT WITH CHECKED LRAT PROOFS}, \code{\# RESULT: no circuit with <= 6 AND gates for roots 0..72}, \code{ALL RECORDED CUBES REPRODUCED} and \code{AXIOM CHECK PASSED}. A single cube can be checked without the driver scripts: \code{gen\_cnf.py mm222 6 --root a,b --helpers i,j} writes its CNF, \code{cadical -q --lrat=true --binary=false} solves it and writes the proof, \code{lrat-check} checks it, and the sizes and sha256 of both files can be compared with the corresponding line of \code{results/sat\_k6\_results.tsv}. On the 4-core machine used here the external pipeline takes about half an hour and needs less than 1\,GB of disk at any time; the Lean build takes about 75 minutes and 25\,GB of disk.

\bibliographystyle{plain}
{\footnotesize\bibliography{refs}}

\end{document}